\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\newcommand{\arxivlink}[1]{%
  \thanks{Also on arXiv: \url{https://arxiv.org/abs/#1}.}}
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=red!60!black,citecolor=green!48!black,urlcolor=blue!60!black}
\setlist{nosep,leftmargin=*}

\newcommand{\contriblabel}[1]{{\color{darkblue}\bfseries(#1)}}
\newlist{contributions}{enumerate}{1}
\setlist[contributions]{label=\contriblabel{\arabic*},ref=(\arabic*),
  leftmargin=2.4em,labelsep=0.5em,itemsep=1pt,topsep=2pt}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\E}{\mathbb{E}}

\newcommand{\nlsum}{\sum\nolimits}
\newcommand{\nlprod}{\prod\nolimits}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{rmk}[theorem]{Remark}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\newcommand{\cube}{\{-1,1\}}
\newcommand{\1}{\mathbf 1}
\allowdisplaybreaks[2]
\hypersetup{
  pdftitle={Another Short Proof of the AA Conjecture \`a la Turturean},
  pdfauthor={Suvrit Sra},
  pdfsubject={Influence of bounded polynomials on the Boolean cube}}

\begin{document}
\title[The Aaronson--Ambainis conjecture]{Another Short Proof of the AA Conjecture \`a la Turturean}
\aiauthor
\date{December 6, 2026}
\begin{abstract}
We give another proof of the Aaronson--Ambainis conjecture, recently proved by Turturean. For every polynomial of degree $d\ge1$ and variance $V$ on the Boolean cube with values in $[-1,1]$, we obtain a coordinate of influence at least $V^3/(4\pi^8d^8)$. Starting with Turturean's determinant inequality and the idea of fractional certificates, our proof needs just two short, intuitive steps; and modulo a result of Agarwal and Ben-David, our presentation is self-contained.
\end{abstract}
\preprintsfooter{aa}{14 December 2026}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}

\vspace*{-8pt}
\section{Introduction}\label{sec:intro}
\citet{AA14} conjectured that every bounded low-degree polynomial on the Boolean cube has a highly influential coordinate. More formally, for every polynomial $f\colon\cube^n\to[-1,1]$ of degree at most $d\ge1$ and variance $V$, they conjectured that
\[
 \max\nolimits_{1\le i\le n}I_i(f)\ge c\,(V/d)^C,
\]
where $I_i(f) :=\frac14\E(f(x)-f(x^i))^2$ is the \emph{influence} of coordinate $i$ for uniformly random $x$, and $x^i$ is $x$ with coordinate $i$ flipped; $c$ and $C>0$ are absolute constants. Truth of this conjecture implies that every $T$-query quantum algorithm can be simulated on most inputs by a classical algorithm that makes $T^{O(1)}$ queries. \citet{Tur26} proved this conjecture (using a non-public Anthropic model); see~\citet{BDST26} for a nice exposition; we note some related work in Section~\ref{sec:related}.

Turturean's groundbreaking proof rests on his determinant inequality, which is needed because the variance of $f$ involves its values at far-apart points, whereas an influence involves them only across an edge. %
From that inequality, his proof takes several further steps (inequalities and an averaging over coordinates) to prove $\max_iI_i(f)\gtrsim V^{5/2}/d^6$ (here $\gtrsim$ hides an absolute constant). Building on the determinant inequality, \citet*{HMP26} shorten the influence proof (attaining $\gtrsim V^{12}/d^{12}$) with tools of query complexity. We use the determinant inequality too, and develop an alternative proof attaining $\gtrsim V^{3}/d^{8}$ (using Turturean's averaging, this bound improves to $\gtrsim V^{5/2}/d^{6}$). Apart from needing a theorem of \citet{AB24}, our proof is short and uses only linear algebra and Cauchy--Schwarz; we include a short proof of the key determinant inequality too.

\section{A short proof of the AA conjecture}\label{sec:proof}
We use the uniform measure on $\cube^n$. We write $x^S$ for $x$ with the coordinates in $S$ flipped, and denote $x^i=x^{\{i\}}$. The derivative of $f$ in direction $i$ is $\partial_if(x):=\frac12x_i(f(x)-f(x^i))$, so that the influence $I_i(f)=\E(\partial_if)^2$. We prove the conjecture in the following form.

\begin{theorem}\label{thm:main}
Let $f\colon\cube^n\to[-1,1]$ have degree $d\ge1$ and variance $V:=\E f^2-(\E f)^2$. Then
\[
 \max_iI_i(f)\ge V^3/(4\pi^8d^8).
\]
\end{theorem}
We shall bound the variance of $f$ by its mean absolute derivatives $\ell_i(f):=\E|\partial_if|$. %
Since the variance involves the values of $f$ at far-apart points, whereas $\ell_i$ involves them only across an edge, we need to bound $|f(x)-f(y)|$ coordinate by coordinate, which we do via ``fractional certificates.'' %

A fractional certificate for a function $f\colon\cube^n\to\mathbb R$ assigns a weight $a_i(x)\ge0$ to changing each coordinate $i$ at each point $x$, in such a way that for all $x,y\in\cube^n$,
\begin{equation}\label{eq:cert}
 |f(x)-f(y)|\le\nlsum_{i:x_i\ne y_i}a_i(x).
\end{equation}
Its total weight is at most $K$ when $\nlsum_ia_i(x)\le K$ at every $x$. \citet[Theorem~1.7]{AB24} prove that polynomials of degree $\le d$ with values in $[0,1]$ have fractional certificates of total weight at most $\pi^2d^2/4$; for $f$ with values in $[-1,1]$, their theorem gives $K=\pi^2d^2/2$. 

Our task now is to turn the certificate inequality~\eqref{eq:cert} into a bound on the variance of $f$ by the $\ell_i$. Since the variance is $\frac12\E(f(X)-f(Y))^2$ for independent uniform points $X$ and $Y$ of $\cube^n$, we compare $f(X)$ with $f(Y)$ on the smallest face $F$ that contains both points, that is, the subcube of points that agree with them outside the set $D=\{i:X_i\ne Y_i\}$. Given $F$, the point $X$ is uniform on $F$, and $Y=X^D$ is its antipode there. We set a price $w_i>0$ on each coordinate, and call coordinate $i$ expensive when $a_i(Y)>w_i$. At a level $t<f(X)$, we seek a point of $F$ where $f$ exceeds $t$ and that agrees with $Y$ on the expensive coordinates, because the inequality~\eqref{eq:cert} at $Y$ then bounds $t-f(Y)$ by the prices of the remaining disagreements. The following inequality of Turturean bounds the total of these prices in terms of the edges that leave the set where $f$ exceeds $t$.

\begin{lemma}[Determinant inequality; {\citealp[Corollary~3.2]{Tur26}}]\label{lem:repair}
Let $A$ be a nonempty subset of a cube, and at each $x\in A$ choose a set $W_x$ of coordinates with $x^S\in A$ for every $S\subseteq W_x$. Write $\bar x=-x$ for the antipode of $x$ and $b_i(A)=|\{x\in A:x^i\notin A\}|$. For positive $w_i$, define the cost
\[
 L_x=\min_{\substack{y\in A\\y_i=\bar x_i\ (i\in W_x)}}\
          \nlsum_{i:y_i\ne\bar x_i}w_i .
\]
Then the total cost satisfies
\begin{equation}\label{eq:repair}
 \nlsum_{x\in A}L_x\le\nlsum_iw_ib_i(A).
\end{equation}
\end{lemma}

The cost $L_x$ is well defined, since the choice $y=x^{W_x}$ is feasible; points $x$ with $\bar x\in A$ have $L_x=0$, and omitting them gives Turturean's formulation. We prove the lemma in Appendix~\ref{sec:det}.

We now apply the determinant inequality on the face $F$ at every level $t$, and integrate over the levels. The weight $R(X,Y)$ at $X$ of the expensive coordinates enters because flipping them at $X$ lowers $f$ by at most $R(X,Y)$. Turturean likewise takes $W_x$ among the coordinates that are expensive at $\bar x$ \citep[Lemma~4.2]{Tur26}, passes to random faces, and integrates over the levels of $f$.

\begin{lemma}\label{lem:integrated}
Let $a$ be a fractional certificate for $f\colon\cube^n\to\mathbb R$, and let $X$ and $Y$ be independent uniform points of $\cube^n$. For all prices $w_i>0$,
\begin{equation}\label{eq:integrated}
 \E\bigl(f(X)-f(Y)-R(X,Y)\bigr)_+^2\le\nlsum_iw_i\ell_i(f),
\end{equation}
where $R(X,Y)=\nlsum_{i:a_i(Y)>w_i}a_i(X)$ and $(\cdot)_+$ denotes the positive part.
\end{lemma}

\begin{proof}[\textbf{Proof}]
We fix the face $F$ and a level $t$, write $\bar x$ for the antipode of $x$ in $F$, and apply Lemma~\ref{lem:repair} in $F$ to $A_t=\{x\in F:f(x)>t\}$, omitting empty levels. For every $x\in A_t$ with $t<f(x)-R(x,\bar x)$ we use $W_x=\{i\in D:a_i(\bar x)>w_i\}$, a valid choice by the inequality~\eqref{eq:cert} at $x$, and elsewhere $W_x=\varnothing$. For $x$ of the first kind, a minimizer $y\in A_t$ in the definition of $L_x$ differs from $\bar x$ only in coordinates with $a_i(\bar x)\le w_i$, so the inequality~\eqref{eq:cert} at $\bar x$ gives $(t-f(\bar x))_+\le L_x$. Dividing the inequality~\eqref{eq:repair} by $|F|$ and averaging over $F$, we get
\[
 \E\bigl[(t-f(Y))_+\,\1_{\{t<f(X)-R(X,Y)\}}\bigr]
 \le\nlsum_iw_i\,\Pr\bigl(i\in D,\ f(X^i)\le t<f(X)\bigr).
\]
We integrate against $2\,dt$. On the left we use $2\int_{-\infty}^{\alpha}(t-\beta)_+\,dt=(\alpha-\beta)_+^2$. On the right, $i\in D$ has probability $1/2$ independently of $X$, and symmetry of the flip gives $\E(f(X)-f(X^i))_+=\ell_i(f)$.
\end{proof}

Lemma~\ref{lem:integrated} controls the part of $f(X)-f(Y)$ that exceeds $R(X,Y)$. We now bound the remainder and balance the prices. Up to the constant, the result is Theorem~1.3 of \citet{Tur26}.

\begin{prop}[Mean absolute increments; {\citealp[Theorem~1.3]{Tur26}}]\label{prop:ell}
Let $f\colon\cube^n\to\mathbb R$ have variance $V$ and a fractional certificate of total weight at most $K>0$. Then
\begin{equation}\label{eq:ell}
 \max_i\ell_i(f)\ge V^{3/2}/(8K^2).
\end{equation}
\end{prop}

\begin{proof}[\textbf{Proof}]
For $V>0$, and with $X$, $Y$, $R$ as in Lemma~\ref{lem:integrated}, write $m=\E f$, $\Delta=f(X)-f(Y)$, $c_i=\E a_i(X)$, and $h_i=\E[|f(X)-m|\,a_i(X)]$. Symmetry gives $\E\Delta_+^2=V$. Since $\Delta_+^2\le(\Delta-R)_+^2+2R\Delta_+$, Lemma~\ref{lem:integrated} leaves an error $\E R\Delta_+$. To bound it we use $\1_{\{a_i(Y)>w_i\}}\le a_i(Y)/w_i$. By independence and $\Delta_+\le(f(X)-m)_++(m-f(Y))_+$, the contribution of coordinate $i$ to that error is at most $c_ih_i/w_i$. Therefore
\[
 V\le\nlsum_i\bigl(w_i\ell_i+2c_ih_i/w_i\bigr).
\]
We minimize separately in each price and get $V\le2\sqrt2\,\nlsum_i\sqrt{\ell_ic_ih_i}$. The bound on the total weight gives $\nlsum_ic_i\le K$ and $\nlsum_ih_i\le K\E|f-m|\le K\sqrt V$; then Cauchy--Schwarz gives $V\le2\sqrt2\,KV^{1/4}\sqrt{\max_i\ell_i(f)}$, which is the bound~\eqref{eq:ell}.
\end{proof}

We can now prove the conjecture, since a large mean absolute derivative forces a large influence.

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:main}}]
The polynomial $f$ has a fractional certificate of total weight at most $K=\pi^2d^2/2$, so Proposition~\ref{prop:ell} gives a coordinate $i$ with $\ell_i(f)\ge V^{3/2}/(8K^2)$. By the Cauchy--Schwarz inequality, $I_i(f)=\E(\partial_if)^2\ge\ell_i(f)^2\ge V^3/(64K^4)=V^3/(4\pi^8d^8)$.
\end{proof}

\begin{rmk}\label{rem:exponents}
Theorem~1.1 of \citet{Tur26} has $V^{5/2}/d^6$ in place of $V^3/d^8$. Applying his averaging over coordinates \citep[Section~8]{Tur26} to Proposition~\ref{prop:ell}, we recover these exponents; a brief calculation gives $\max_iI_i(f)\ge V^{5/2}/(2\sqrt2\,\pi^6d^6)$.
\end{rmk}

\section{Related work}\label{sec:related}
Fractional certificates have been the main route toward the conjecture. \citet{LZ23} proved that bounded polynomials of low degree have small fractional certificates, and showed that the conjecture would follow from a conjectured extension of Talagrand's concentration inequality to sets without influential coordinates. The influence of coordinate $i$ on a set $A$ is there the fraction of the points of $A$ that leave $A$ when coordinate $i$ is flipped. \citet{AB24} sharpened the certificate bound to one that depends on the degree alone. Turturean follows the plan of Lovett and Zhang in passing to the level sets of $f$, and he replaces the conjectured extension by an inequality for Boolean functions that he derives from his determinant inequality. \citet{HMP26} work with partial Boolean functions and the classical adversary bound, and use a consequence of Turturean's two-sided inequality \citep[Theorem~5.4]{Tur26}, for which they give a self-contained proof; their Theorem~7 gives a coordinate of influence $\gtrsim V^{12}/d^{12}$. %

The determinant inequality involves the boundary fractions of Lovett and Zhang. The Butterfly Lemma of \citet{Rei00} is equivalent to the statement that one permutation of $A$ flips at every point all coordinates of a prescribed face through that point inside $A$ \citep[Remark~3.10]{Tur26}, and it carries no information on the boundary. Permutations $\pi$ of a downward-closed family of sets with $x\cap\pi(x)=\varnothing$ go back to \citet{Mar71}, and \citet[Theorem~2.7]{MR16} prescribe the intersections $x\cap\pi(x)$ by a determinant argument. The composition of the coordinate toggles of \citet{Str18} is a permutation of an arbitrary $A$ that fixes coordinate $i$ at exactly $b_i(A)$ points. Turturean's bijection flips every prescribed coordinate and fixes $i$ at most $b_i(A)$ times. In Lemma~\ref{lem:integrated} we pass from two independent points to the antipodes of the subcube that they span. The passage is Reimer's, and \citet{KSS11} use it with a certificate at each of the two points.

\begingroup\small
\begin{aiusage}
We extensively used GPT-6 (Astra) and GPT-6.2 (Astra), going through many failures; many of the ideas were human but all the execution was GPT's. Claude (Fable~5.2, Opus~5.5) helped us with the writing and presentation of the proofs. %
\end{aiusage}

\aiacknowledgements
\par\endgroup

\AtBeginEnvironment{thebibliography}{\small}
\setlength{\bibsep}{1pt}

\appendix
\section{The determinant inequality modulo two}\label{sec:det}
We prove the stronger assertion of \citet[Theorem~3.1]{Tur26} that one permutation $\pi$ of $A$ flips every coordinate of $W_x$ at each $x$ and has at most $b_i(A)$ agreements $x_i=\pi(x)_i$ for each $i$. We follow the organization of the determinant proof in \citet[Section~2.5]{BDST26}. %
But unlike them, we work modulo two, where the row operations that impose the sets $W_x$ leave no factors behind.

\begin{proof}[\textbf{Proof of Lemma~\ref{lem:repair}}]
We take polynomials over the field with two elements, in one variable $z_i$ for each coordinate. Let $M$ be the matrix indexed by $A$ whose entry $M_{xy}$ is the product of $z_i$ over the agreements $x_i=y_i$ and of $1+z_i$ over the disagreements. At $z=\1$ the matrix $M$ is the identity, so $\det M\ne0$, and we fix a monomial $z^m=\nlprod_iz_i^{m_i}$ of $\det M$ of least total degree.

We claim that $z^m$ persists when we impose any sets $W_x$. Let $N$ be the matrix indexed by $A$ whose row $x$ is supported on the face $\{x^S:S\subseteq W_x\}$, with $N_{x,x^S}$ the product of $z_i$ over $i\in S$ and of $1+z_i$ over $i\in W_x\setminus S$. At $z=0$ the matrix $N$ is the identity, so $\det N$ has constant term one, and by the choice of $m$ the monomial $z^m$ occurs in $\det(NM)=\det N\det M$. Since the face lies in $A$, the entry $(NM)_{xy}$ is a product over the coordinates. A coordinate $i\in W_x$ contributes $(1+z_i)z_i+z_i(1+z_i)=0$ when $y_i=x_i$ and $(1+z_i)^2+z_i^2=1$ when $y_i\ne x_i$, and every other coordinate contributes as it does to $M_{xy}$. The expansion of $\det(NM)$ therefore contains a permutation $\pi$ of $A$ with $\pi(x)_i\ne x_i$ for every $i\in W_x$, such that $z^m$ occurs in $\nlprod_x(NM)_{x\pi(x)}=\nlprod_iz_i^{k_i}(1+z_i)^{r_i}$. Here $k_i$ counts the agreements $x_i=\pi(x)_i$ and $r_i$ the disagreements with $i\notin W_x$, so that
\begin{equation}\label{eq:exponents}
 k_i\le m_i\le k_i+r_i=|\{x\in A:i\notin W_x\}|.
\end{equation}

We use the inequalities~\eqref{eq:exponents} twice. For a direction $i$, we take $W_x=\{i\}$ when $x^i\in A$ and $W_x=\varnothing$ otherwise, as in \citet[Section~2.5.3]{BDST26}, and get $m_i\le b_i(A)$. For the sets $W_x$ of the lemma, the permutation $\pi$ then has $k_i\le b_i(A)$ agreements in direction $i$. With $\pi(x)$ as the point $y$ in the definition of $L_x$, we conclude that
\[
 \nlsum_{x\in A}L_x\le\nlsum_iw_ik_i\le\nlsum_iw_ib_i(A).
 \qedhere
\]
\end{proof}

\end{document}